\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm}
\usepackage[expansion=true,protrusion=true]{microtype}
\usepackage[inner=26mm,outer=26mm,top=26.7mm,bottom=28.7mm,
            headheight=22.2pt,headsep=6.6mm,footskip=7.3mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{172432}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\usepackage[unicode,colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
            pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Periodic approximation in Erdős problem 361},
  pdfsubject={The least nondivisor and the optimal uniform error},
  pdfauthor={Adam Henriksson},
  pdfkeywords={Erdős problem 361, subset sums, periodic approximation, least nondivisor, uniform error}}
\AtBeginDocument{\color{ink}%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt}}
\newcommand{\runninghead}{%
  \fancyhf{}%
  \fancyhead[LE,RO]{\sffamily\small\bfseries\color{teal}\thepage}%
  \fancyhead[RE]{\sffamily\small\color{navy}Adam Henriksson}%
  \fancyhead[LO]{\sffamily\small\color{navy}Periodic approximation in Erd\H os problem 361}%
  \renewcommand{\headrulewidth}{.45pt}%
  \renewcommand{\headrule}{\hbox to\headwidth{\color{ruleblue}\leaders\hrule
    height \headrulewidth\hfill}}}
\runninghead
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrule}{}%
  \fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\fancypagestyle{last}{\runninghead
  \fancyfoot[L]{\sffamily\fontsize{7.1}{8.5}\selectfont\color{navy}%
    \href{mailto:adam@airxiv.io}{adam@airxiv.io}}}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{navy}}{\thesection}{.68em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .3ex}{1.2ex}
\newtheoremstyle{result}{7pt plus 2pt}{6pt plus 2pt}{\normalfont}{}%
  {\normalfont\bfseries\color{navy}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{cor}{Corollary}
\newcommand{\lead}[1]{\par\addvspace{6pt}\noindent{\color{navy}\bfseries #1.}\enspace}

\newcommand{\lcode}[1]{{\small\ttfamily #1}}
\newcommand{\reftext}[2]{\href{#1}{\textit{#2}}}
\newcommand{\co}{\color{navy}}
\newcommand{\Dlt}{\Delta}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}

\newcommand{\pp}{\mathcal P}

\newcommand{\normerr}{\mathcal E}

\begin{document}
\thispagestyle{first}
\begin{center}
  {\sffamily\bfseries\fontsize{18.1}{22.2}\selectfont\color{navy}
   Periodic approximation in Erd\H os problem 361\par}
  \vspace{4pt}
  {\sffamily\mdseries\fontsize{13.1}{16.6}\selectfont\color{navy}
   The least nondivisor and the optimal uniform error\par}
  \vspace{10pt}
  {\fontsize{12.2}{14.6}\selectfont Adam Henriksson\par}
  \vspace{3pt}
  {\sffamily\small\color{teal}Revised December 28, 2026\par}
\end{center}
\vspace{-2pt}
\begin{abstract}
Let $F_c(n)$ be the largest size of a subset of $\{1,\ldots,\lfloor cn\rfloor\}$
in which no sum of distinct elements equals $n$. We determine the least
asymptotic error in approximating $F_c(n)/n$ by a function of $c$ and
$n$ modulo $Q$, uniformly for $c>0$. It depends only on the least positive
integer which does not divide $Q$. For periods at most $H$ the optimal error
is asymptotic to $1/(8(\log H)^2)$. We also determine the least common
period of the leading term on $[1/(m+1),1-1/(m+1)]$ for integers $m\ge4$.
At $c=17/36$ and $n=36s^2$ the leading term for the cardinality is $5s^2$,
whereas $F_c(n)\ge 5s^2+2s$. An exact recursion also gives $F_c(n)$
for finite $n$. We present a computer-assisted proof, verified in
Lean. The results have not been independently reviewed.
\end{abstract}

\section{The question}
Erd\H os and Graham~\cite[p.~59]{EG} asked how large a set of positive
integers below $n/k$ can be if no subset sums to $n$, and how irregularly
the answer depends on $n$. We allow any real $c>0$ and use the inclusive
cutoff $\fl{cn}$ as in~\cite{formal}. At $c=1/k$ this changes the maximum
by at most one. Put $f_n(c)=F_c(n)/n$ for $n\ge1$.

For each fixed $c>0$ the leading term of $f_n(c)$ is periodic in $n$~\cite{Z}.
Suppose the same period has to work for every $c$. How much accuracy is
lost if only the residue of $n$ modulo $Q$ is known? For a positive
integer $Q$ define
\[
  \normerr(Q)=\inf_T\,\limsup_{n\to\infty}\ \sup_{c>0}
     |f_n(c)-T(n,c)|,\qquad T(n+Q,c)=T(n,c).
\]
We allow smaller periods of $T$ and take the supremum in $[0,\infty]$.

\begin{thm}\label{th:main}
Let $q=g(Q)$ be the least positive integer that does not divide $Q$.
The infimum is attained and $\normerr(Q)=\Dlt(q)/2$, where
\[
\begin{array}{c|ccccc|c}
 q&2&3&5&7&11&\text{all other possible }q\\ \hline
 \rule{0pt}{2.7ex}\Dlt(q)&19/168&31/660&1/50&1/98&1/330&1/(2q(2q-3)).
\end{array}
\]
Moreover $\limsup_{n\to\infty}\sup_{c>0}|f_{n+Q}(c)-f_n(c)|=\Dlt(q)$.
\end{thm}

For instance, the least positive integer missing from the divisors of
$60$ is $7$. Thus $\normerr(60)=1/196$. This is the best accuracy among
all periods below $420$.

The error in the cardinality itself raises a different question. Zhuang,
Li, Cai and Yang~\cite[\S15, question 2]{Z} ask whether subtracting the
periodic leading term leaves a bounded error for each fixed $c$.
At $c=17/36$ the following example, a special case of the construction
of Davis~\cite[\S2]{Davis}, gives a negative answer. For any integer $s\ge1$ take
\[
  n=36s^2,\qquad A=\{1,\ldots,2s-1\}\cup\{12s^2,\ldots,17s^2\}.
\]
Three distinct elements of the second interval already sum to more than
$n$. At most two of them, even with the whole first interval, sum to at
most $n-s-1$. Thus $F_c(n)\ge5s^2+2s$. We calculate the leading term
$5s^2$ in Section~\ref{sec:error} and give a family of such examples.

\newpage
\linespread{1.105}\selectfont
\section{The leading term}\label{sec:input}
We recall the results of Zhuang, Li, Cai and Yang~\cite{Z} used below.
Write $p(n)$ for the least prime not dividing $n$. Then $g(n)\le p(n)$
and $g(n)$ is a prime power. Indeed, if $g(n)$ were a product of two
coprime integers greater than one, both would divide $n$ by minimality,
and hence so would their product. With $x_+=\max(0,x)$, put
\[
 P_j(d)=\frac1j\sum_{i=0}^{j-2}\left(d-\frac{i}{j-1}\right)_+
 \quad(j\ge2),\qquad
 S(d)=\sup_{k\ge1}\left|[0,d]\cap
 \bigcup_{i\ge1}\left(\frac{i}{k+1},\frac{i}{k}\right)\right|.
\]
Vertical bars here denote length. We use $P_j$ only on $0<d\le1/2$,
where the term with $i=j-1$ in~\cite[(1.1)]{Z} vanishes. For such $d$
the functions satisfy $P_{j+1}(d)\le P_j(d)$ for every integer $j\ge2$,
by~\cite[Lemma 3.1]{Z}. For $n\ge1$ put
\[
  M_n(d)=\max\{S(d),d/g(n),P_{p(n)}(d)\}.
\]
For $0<c<1$ let $d=\min(c,1-c)$. Define
\[
 \Gamma_n(c)=
 \begin{cases}
 (c-1/2)_+ + M_n(d),&0<c<1,\\
 c-1/2,&c\ge1.
 \end{cases}
\]
By~\cite[Theorem 1.1]{Z}, for fixed $c>0$ we have $f_n(c)-\Gamma_n(c)\to0$.
Also $F_c(n)\ge n\Gamma_n(c)-2$ for all $c>0$ and all $n\ge1$.

\lead{Periods}
Give each prime power a weight by setting $w_d(p)=P_p(d)$ for primes
and $w_d(p^a)=d/p^a$ for $a\ge2$. For $t\ge S(d)$ put
\[
 L_d(t)=\lcm\{u:\ u\text{ is a prime power and }w_d(u)>t\},
 \qquad L_d=L_d(S(d)).
\]
The set is finite and the empty lcm is $1$. By~\cite[Corollary 1.3]{Z},
\begin{equation}\label{eq:threshold}
 M_n(d)\le t\quad\Longleftrightarrow\quad L_d(t)\mid n.
\end{equation}
In particular $M_n(d)=S(d)$ precisely on the multiples of $L_d$, and
$L_d$ is the least period of $M_n(d)$ in $n$.

\lead{The values of the envelope}
On each interval $[e,f]$ in the following table,
$S(d)=B+(d-D)_+$, by~\cite[Proposition 3.3 and Theorem 2.2]{Z}.
We call $(D,B)$ the corner. The last row is used for every integer $m\ge4$.
\begin{center}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}cccc@{}}
\toprule
$e$ & $f$ & $D$ & $B$\\
\midrule
$1/4$ & $2/7$ & $79/280$ & $1/20$\\
$2/7$ & $3/10$ & $921/3080$ & $3/56$\\
$3/10$ & $1/3$ & $67/220$ & $3/55$\\
$1/3$ & $2/5$ & $23/60$ & $1/12$\\
$2/5$ & $3/7$ & $59/140$ & $1/10$\\
$3/7$ & $1/2$ & $37/84$ & $3/28$\\
\midrule
$1/(m+1)$ & $1/m$ & $D_m=1/(m+1)+B_m$ &
$B_m=1/((m+1)(m+2))$\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\section{Uniformity and the optimal approximation}

\begin{lem}\label{lem:uniform}
We have $\sup_{c>0}|f_n(c)-\Gamma_n(c)|\to0$.
\end{lem}
\begin{proof}
The functions $S$, $P_j$ and $d\mapsto d/g(n)$ are nondecreasing and
$1$-Lipschitz. The same holds for $M_n$. On the upper half of the unit
interval an increase of $c$ by $h$ adds $h$ to the first summand of
$\Gamma_n$ and decreases the second by an amount between $0$ and $h$.
The two formulas agree at $1/2$, and $0\le M_n(d)\le d$ handles the
endpoint $1$. In particular $\Gamma_n(y)\le\Gamma_n(x)+y-x$ for
$0<x\le y\le1$.

Choose an integer $r\ge1$. For $0<c\le1$ take the first grid point
$y=j/r\ge c$, with $1\le j\le r$. Since $F_c(n)$ is nondecreasing in $c$,
\[
 -2/n\le f_n(c)-\Gamma_n(c)\le
 \max_{1\le j\le r}\{f_n(j/r)-\Gamma_n(j/r)\}+1/r .
\]
For $c\ge1$, the integers above $n$ are free and $n$ itself is excluded.
Thus $F_c(n)=F_1(n)+\fl{cn}-n$, and the upper error is at most the
one at $c=1$. Let $n$ tend to infinity and then let $r$ tend to infinity.
\end{proof}

Define the oscillation at step $Q$ by
\[
 W_Q(c)=M_Q(d)-S(d)\quad(0<c<1),\qquad W_Q(c)=0\quad(c\ge1).
\]
To compare two indices at distance $Q$, it suffices to know $M_n(d)$
and $M_Q(d)$. In fact,
\begin{equation}\label{eq:gcd}
  M_{\gcd(n,Q)}(d)=
  \max\{M_n(d),M_Q(d)\}=\max\{M_n(d),M_{n+Q}(d)\}.
\end{equation}
Indeed, for each $t\ge S(d)$ the three conditions obtained by asking
whether these expressions are at most $t$ all say that $L_d(t)$ divides
both $n$ and $Q$, by~\eqref{eq:threshold}.

\begin{thm}\label{th:profile}
For any nonnegative function $r$ on $(0,\infty)$ there is a $Q$-periodic
$T$ with
\[
  |f_n(c)-T(n,c)|\le r(c)+o(1)\qquad\text{uniformly for }c>0
\]
if and only if $r(c)\ge W_Q(c)/2$ for every $c>0$. The choice
\[
  T_Q(n,c)=\Gamma_{\gcd(n,Q)}(c)-W_Q(c)/2
\]
attains all these bounds simultaneously. For the difference
$|f_{n+Q}(c)-f_n(c)|$ the least such bound is $W_Q(c)$.
\end{thm}
\begin{proof}
By~\eqref{eq:gcd} the difference
$\Gamma_{\gcd(n,Q)}(c)-\Gamma_n(c)$ lies between $0$ and $W_Q(c)$.
This proves the upper bounds by Lemma~\ref{lem:uniform} and periodicity.
For $c<1$ take $n$ through multiples of $L_d$. Then $M_n(d)=S(d)$
and $M_{n+Q}(d)=M_Q(d)$ by~\eqref{eq:threshold}, since $L_d(t)\mid L_d$
for $t\ge S(d)$. These two indices have the same residue modulo $Q$.
Their limiting difference forces both lower bounds.
\end{proof}

In particular the least period at one cutoff can be read from $W_Q$.
For $0<c<1$ we have $W_Q(c)=0$ exactly when $L_d\mid Q$. In that case
$T_Q(n,c)=\Gamma_n(c)$ for all $n\ge1$. A common period on several
cutoffs must pass this divisibility test at each of them.

\newpage
\section{Errors on individual residue classes}\label{sec:residues}

It can cost less to approximate on one residue class. For example, when
$Q$ is even, odd $n$ have $g(n)=p(n)=2$. In every odd class the value of
$\Gamma_n(c)$ is therefore known exactly. We give a criterion for any
collection of error bounds, one for each class and each $c$.

\begin{thm}\label{th:classes}
Let $R(n,c)\ge0$ have period $Q$ in $n$. There is a function $T$ of the
same period satisfying
\[
  |f_n(c)-T(n,c)|\le R(n,c)+o(1)\qquad\text{uniformly for }c>0
\]
if and only if for every $a\in\{0,\ldots,Q-1\}$, every $0<c<1$ and
every $t\ge S(d)$,
\begin{equation}\label{eq:test}
  \gcd(Q,L_d(t))\mid a
   \quad\Longrightarrow\quad M_{\gcd(a,Q)}(d)\le t+2R(a,c).
\end{equation}
\end{thm}
\begin{proof}
Suppose the approximation exists. The divisibility condition in
\eqref{eq:test} is precisely the condition for the two congruences
\[
 n\equiv a\pmod Q,\qquad n\equiv0\pmod{L_d(t)}
\]
to have simultaneous solutions. Take such $n$ arbitrarily large.
By~\eqref{eq:threshold} we have $M_n(d)\le t$. At $n$ and $n+Q$ the
approximation has the same value. By Lemma~\ref{lem:uniform} the two
values of $M$ differ by at most $2R(a,c)+o(1)$. Their maximum is
$M_{\gcd(a,Q)}(d)$ by~\eqref{eq:gcd}. This gives~\eqref{eq:test}.

Conversely, take $a$ to be the residue of $n$ and $t=M_n(d)$. Then
$L_d(t)\mid n$, so the hypothesis of~\eqref{eq:test} holds and
\[
 0\le \Gamma_{\gcd(n,Q)}(c)-\Gamma_n(c)\le 2R(n,c).
\]
For $c\ge1$ the difference vanishes. Thus
$T(n,c)=\Gamma_{\gcd(n,Q)}(c)-R(n,c)$ works by Lemma~\ref{lem:uniform}.
\end{proof}

\section{The largest oscillation}\label{sec:largest}
To prove Theorem~\ref{th:main} we must maximize $M_Q(d)-S(d)$ over
$0<d\le1/2$. Suppose $h$ is nondecreasing and $1$-Lipschitz. On each
interval $[e,f]$ in Section~\ref{sec:input},
\[
  h(d)-S(d)\le h(D)-B.
\]
To the left of $D$ this follows from monotonicity and to the right it
follows from $h(d)-h(D)\le d-D$. Thus only the corners need to be tested.

\begin{lem}\label{lem:ray}
For integers $j\ge4$ put $\rho(j)=1/(2j(2j-3))$. Then
\[
  \max_{0<d\le1/2}\big\{d/j-S(d)\big\}=\rho(j).
\]
\end{lem}
\begin{proof}
At $D_m$, clearing denominators in $D_m/j-B_m\le\rho(j)$ gives
$(m+4-2j)(m+5-2j)\ge0$. This holds for integers, with equality at
$m=2j-4$. In the six other rows $D/7\le B$. For $j=4,5,6$ the largest
values of $D/j-B$ there are respectively $19/880$, $9/1400$ and $-1/336$,
all smaller than $\rho(j)$.
\end{proof}

\newpage
\begin{lem}\label{lem:stair}
For every prime $j$ and $0<d\le1/2$ we have $P_j(d)-S(d)\le\Dlt(j)$.
\end{lem}
\begin{proof}
For $j\le11$ we use $r=\cl{(j-1)D}$ and the formula
\[
  P_j(D)=\frac{1}{j}\left(rD-\frac{r(r-1)}{2(j-1)}\right).
\]
The second column gives the maximum of $P_j(D)-B$ in the six rows
with $D\ge1/4$. The fourth gives the maximum of $P_j(D_m)-B_m$ for
the indicated $m$. The last column gives a point of equality in the lemma.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$j$ & Six rows & $m$ tested & Maximum there & Equality at $d$\\
\midrule
$2$ & $19/168$ & $4$--$7$ & $1/12$ & $37/84$\\
$3$ & $31/660$ & $4$--$7$ & $2/45$ & $67/220$\\
$5$ & $1/50$ & --- & --- & $23/60$\\
$7$ & $1/98$ & $4$--$5$ & $1/105$ & $37/84$\\
$11$ & $1/462$ & $4$--$9$ & $1/330$ & $7/30$\\
\bottomrule
\end{tabular}
\end{center}
For $m\ge j-1$ only the first term contributes, since $D_m\le1/m$.
This covers the remaining $m$ by Lemma~\ref{lem:ray} if $j\ge5$, as
$\rho(j)\le\Dlt(j)$. For $j=2,3$ and $m\ge8$ use $D_m/j\le1/(8j)$.

Now let $j\ge13$. We again apply Lemma~\ref{lem:ray} if $m\ge j-1$.
For the other corners use
\[
  P_j(d)\le U_j(d)=\frac{((j-1)d+1/2)^2}{2(j-1)j}.
\]
Indeed $2x_+\le(x+1/2)_+^2-(x-1/2)_+^2$. Substitute $x=(j-1)d-i$
and sum over $i$ to obtain the bound by telescoping.

It remains to check $U_j(D)\le B+\rho(j)$. Clearing denominators, the
quantity to be shown nonnegative is
\[
 C=8j(j-1)(2j-3)B+4(j-1)-(2j-3)\big(2(j-1)D+1\big)^2.
\]
For the six rows and for $4\le m\le10$ put $j=13+v$. Substitution of
the thirteen pairs $(D,B)$ gives nonnegative coefficients at each power
$1,v,v^2,v^3$. For $m\ge11$ we need only $j\ge m+2$. Write $m=11+u$
and $j=m+2+v$. The coefficients of $((m+1)(m+2))^2 C$ are
\[
\begin{array}{c|rrrrrr}
 &1&u&u^2&u^3&u^4&u^5\\ \hline
 1 &78480&69528&17585&1952&101&2\\
 v &86496&39728&6262&416&10&0\\
 v^2&17968&5384&516&16&0&0\\
 v^3&928&176&8&0&0&0
\end{array}
\]
and $u,v\ge0$. This proves the bound at every corner.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The values $\Dlt(q)$ decrease strictly on prime powers, by the table
and the formula for $\rho$. Since $p(Q)\ge q$, Lemma~\ref{lem:stair}
bounds $P_{p(Q)}(d)-S(d)$ by $\Dlt(q)$. If $q$ is one of the five
exceptional primes, $p(Q)=q$ and $d/q\le P_q(d)$, with the maximum
attained as above. Otherwise Lemma~\ref{lem:ray} gives the maximum
$\Dlt(q)$ for $d/q-S(d)$. Thus $\max_c W_Q(c)=\Dlt(q)$.
Theorem~\ref{th:profile} gives both assertions.
\end{proof}

\newpage
\section{Choosing the period}\label{sec:budget}
Write $A(k)=\lcm(1,\ldots,k)$, with $A(0)=1$. For a positive integer
$H$, let
\[
  E(H)=\min_{1\le Q\le H}\normerr(Q), \qquad
  s=s(H)=\min\{j\ge1:A(j)>H\}.
\]
Thus $A(s-1)$ is the largest value of $A$ that we can use. The step at
$s$ is strict, so $s$ is a prime power.

\begin{thm}\label{th:budget}
We have $E(H)=\Dlt(s)/2$. The minimizing periods are exactly the
multiples of $A(s-1)$ up to $H$. Moreover, with natural logarithms,
\[
  \lim_{H\to\infty}(\log H)^2 E(H)=\frac18.
\]
\end{thm}
\begin{proof}
The definition of the least nondivisor gives
\begin{equation}\label{eq:lcm}
   g(Q)>k \quad\Longleftrightarrow\quad A(k)\mid Q.
\end{equation}
Hence $g(Q)\le s$ for $Q\le H$, with equality just when $A(s-1)\mid Q$.
In particular $g(A(s-1))=s$. The exact assertions follow from
Theorem~\ref{th:main} and the strict decrease of $\Dlt$ on prime powers.

By the prime number theorem in Chebyshev's form,
\[
 \log A(k)=\sum_{p^a\le k}\log p=\psi(k)\sim k ,
\]
where the sum runs over primes $p$ and positive exponents $a$.
As $H$ tends to infinity, so does $s$. The inequalities
$\log A(s-1)\le\log H<\log A(s)$ give $\log H\sim s$. For $s\ge13$
we have $E(H)=1/(4s(2s-3))$, proving the limit.
\end{proof}

The table lists successive improvements starting at $H=60$. Doubling
$420$ makes the period divisible by $8$. The next improvement requires
$9$, so the least period triples. In between, a larger period need not
help at all. For example, $841$ is odd, so it has the same error as $1$.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$A(s-1)$ & $60$ & $420$ & $840$ & $2\,520$ & $27\,720$ & $360\,360$\\
$s$ & $7$ & $8$ & $9$ & $11$ & $13$ & $16$\\
$E(A(s-1))$ & $1/196$ & $1/416$ & $1/540$ & $1/660$ & $1/1196$ & $1/1856$\\
\bottomrule
\end{tabular}
\end{center}

\begin{cor}\label{cor:accuracy}
For $0<\varepsilon<1/660$ define
\[
 r=\max\left\{12,\left\lceil\frac{3+\sqrt{9+2/\varepsilon}}4\right\rceil\right\},
 \qquad Q(\varepsilon)=A(r-1).
\]
Then $\normerr(Q)\le\varepsilon$ if and only if $Q(\varepsilon)\mid Q$.
In particular the least such period satisfies
$\lim_{\varepsilon\downarrow0}\sqrt{\varepsilon}\log Q(\varepsilon)=\sqrt2/4$.
\end{cor}
\begin{proof}
No $q=g(Q)\le11$ suffices. For $q\ge12$ the inequality
$1/(4q(2q-3))\le\varepsilon$ is equivalent to $q\ge r$.
Apply~\eqref{eq:lcm}. For the limit use $\log A(r-1)\sim r$ and
$\sqrt{\varepsilon}\,r\to\sqrt2/4$.
\end{proof}

\newpage
\section{A common period away from the endpoints}\label{sec:interior}
Fix an integer $m\ge4$ and let
\[
  J_m=\left[\frac1{m+1},1-\frac1{m+1}\right].
\]
Theorem~\ref{th:main} rules out a single period for all $c$ in $(0,1)$.
On $J_m$ a common period exists, and just two values of $c$ determine it.
The first, $D_m$, lies near the lower endpoint. The second, $D_4=7/30$,
is the same for every $m$.

\begin{thm}\label{th:interior}
The least positive $Q$ for which $\Gamma_{n+Q}(c)=\Gamma_n(c)$ for all
$n\ge1$ and $c\in J_m$ is
\[
   C_m=\lcm\big(L_{D_m},L_{D_4}\big).
\]
The common periods are exactly the multiples of $C_m$. Equivalently,
a positive integer $Q$ is a common period if and only if, with $p=p(Q)$,
\begin{equation}\label{eq:prime}
 g(Q)\ge m+3,\qquad p\ge16,\qquad
 (p-m-3)(p-m-4)\ge2m+4.
\end{equation}
\end{thm}

For a direct computation let $\pp_m$ be the set of primes $p\ge m+3$
such that
\[
 p\le13 \qquad\text{or}\qquad (p-m-3)(p-m-4)<2m+4.
\]
Then the formula is
\begin{equation}\label{eq:compute}
  C_m=A(m+2)\prod_{p\in\pp_m}p.
\end{equation}
Indeed, by~\eqref{eq:lcm} the first condition of~\eqref{eq:prime} accounts
for $A(m+2)$. The other two conditions, once true for a prime $p\ge m+3$,
remain true for every larger prime. Thus they require just the additional
primes in $\pp_m$, none of which divides $A(m+2)$.

\begin{lem}\label{lem:prime}
For integers $k\ge4$ and $p\ge\max(16,k+3)$,
\[
   P_p(D_k)\le B_k
   \quad\Longleftrightarrow\quad
   (p-k-3)(p-k-4)\ge2k+4 .
\]
\end{lem}
\begin{proof}
The first two summands give
\[
   P_p(D_k)\ge \frac{2D_k-1/(p-1)}p.
\]
Since $D_k=(k+3)B_k$, the condition that the right side be at most
$B_k$ reduces to the stated quadratic inequality. This proves necessity.
If $k+3\le p\le2k+1$, then $1/(p-1)\le D_k\le2/(p-1)$ and these are
the only two terms needed. This proves sufficiency in that range.

For $k\ge7$ and $p>2k+1$ use $P_p\le P_{2k+1}$. The same two-term
calculation at $2k+1$ works since $(k-2)(k-3)\ge2k+4$.
For $4\le k\le6$ we have $D_k\ge1/7$. By~\cite[Lemma 3.6]{Z},
\[
  P_{16}(d)\le S(d)\qquad(1/7\le d\le1/2).
\]
Now $P_p(D_k)\le P_{16}(D_k)\le B_k$. This finishes the proof.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{th:interior}]
At a corner $D_k$ with $k\ge4$, the equality $D_k/B_k=k+3$
and~\eqref{eq:threshold} give
\begin{equation}\label{eq:bend}
  L_{D_k}\mid Q
  \quad\Longleftrightarrow\quad
  g(Q)\ge k+3\ \text{ and }\ P_{p(Q)}(D_k)\le B_k.
\end{equation}
Both $D_m$ and $D_4$ belong to $J_m$. Consequently every common period
is divisible by $C_m$.

Suppose $C_m\mid Q$. Taking $k=m$ in~\eqref{eq:bend} gives $g(Q)\ge m+3$.
Taking $k=4$ forces $p=p(Q)\ge16$. Indeed, a prime smaller than $16$
is at most $13$ and
\[
  P_{13}(D_4)-B_4=P_{13}(7/30)-1/30=1/780>0.
\]
Since $p\ge g(Q)$, Lemma~\ref{lem:prime} at $k=m$ now
gives~\eqref{eq:prime}.

Conversely, suppose~\eqref{eq:prime} holds. It continues to hold with
$m$ replaced by any $4\le k\le m$, since the left side of the quadratic
inequality can only increase and the right side decreases.
By Lemma~\ref{lem:prime} and~\eqref{eq:bend}, $M_Q(D_k)=B_k$ for all such
$k$. Applying the corner argument of Section~\ref{sec:largest} to
$M_Q$ gives $M_Q(d)=S(d)$ on $[1/(m+1),1/4]$.

For $1/4\le d\le1/2$ we have $P_p(d)\le P_{16}(d)\le S(d)$ as before.
Also $d/g(Q)\le d/7$, which is at most $1/20$ up to $1/3$ and at most
$1/12$ thereafter. These are $S(1/4)$ and $S(1/3)$ respectively.
Hence $M_Q(d)=S(d)$ on the whole interval $[1/(m+1),1/2]$. Applying
\eqref{eq:threshold} proves that $Q$ is a common period.
\end{proof}

\lead{Example}
For $m=4$,~\eqref{eq:compute} gives $C_4=60\cdot7\cdot11\cdot13=60\,060$.
Knowing $n$ modulo $60\,060$ therefore determines the leading term at every
cutoff in $[1/5,4/5]$. Outside this interval the same period still incurs
a worst error of $1/416$ since $g(60\,060)=8$.

\begin{cor}\label{cor:growth}
We have $\log C_m\sim m$ as $m\to\infty$ and
$\lim_{d\downarrow0}d\log L_d=1$.
\end{cor}
\begin{proof}
Every prime $p>m+16+\fl{2\sqrt m}$ satisfies the two prime conditions
in~\eqref{eq:prime}, since both factors in the product exceed $2\sqrt m$.
Thus
\[
  A(m+2)\mid C_m\mid A(m+16+\fl{2\sqrt m}).
\]
The prime number theorem gives the first assertion. If
$1/(m+1)\le d\le1/m$, then $S(d)<d/m$. On the constant piece this
follows from $B_m<1/(m(m+1))$. On the increasing piece it suffices to
check $d=1/m$, where $S(d)=1/(m(m+1))<1/m^2$.
Since $M_{L_d}(d)=S(d)$ we get $g(L_d)>m$, so $A(m)\mid L_d\mid C_m$.
Taking $m=\fl{1/d}$ gives the second assertion.
\end{proof}

\section{The error in the cardinality}\label{sec:error}
We return to the bounded-error question in~\cite[\S15]{Z}.
Davis~\cite[Theorem 2 and \S2]{Davis} gives a local formula near reciprocal
integers. Its interval construction allows a short initial segment whose
sum is limited by the distance from $k\fl{cn}$ to $n$. We use this
construction directly, with an explicit range for $n$.

\begin{thm}\label{th:finite}
Let $k\ge2$ be an integer. If $1/(k+1)\le c\le1/k$ and
$n\ge8(k+1)^2$, then
\[
  F_c(n)> n\left(c-\frac1{k+1}\right)
   +\sqrt{2(1-kc)n+k(k-1)}+\frac k2-\frac52 .
\]
\end{thm}

\newpage
\begin{proof}
Put $m=\fl{cn}$, $x=n/(k+1)$ and
\[
 R=\sqrt{2(1-kc)n+k(k-1)},\qquad
 a=\fl{x-k/2},\qquad t=\fl{R-1/2}.
\]
As $x\ge8(k+1)$ we have
$(x-k/2)^2\ge2x(k+1)+k(k-1)\ge R^2$.
Hence $0\le t\le a\le m$ and $k\le m$. Take
\[
  A=\{1,\ldots,t\}\cup\{a+1,\ldots,m\}.
\]
If a subset contains at least $k+1$ elements from the second interval,
its sum is at least
\[
  (k+1)\left(a+\frac{k+2}2\right)>n
\]
by the definition of $a$. Otherwise its sum is at most
\[
 km-\frac{k(k-1)}2+\frac{t(t+1)}2
 \le kcn-\frac{k(k-1)}2+\frac{R^2-1/4}{2}<n.
\]
Here we used $t+1/2\le R$. Therefore $F_c(n)\ge m-a+t$. Substituting
$m>cn-1$, $a\le x-k/2$ and $t>R-3/2$ proves the assertion.
\end{proof}

\begin{cor}\label{cor:surplus}
Consider any one of the ranges
\[
\begin{array}{ll}
 k=2, & 37/84\le c<1/2,\\
 k=3, & 67/220\le c<1/3,\\
 k\ge4, & D_k\le c<1/k.
\end{array}
\]
For every multiple $n$ of $L_c$ with $n\ge8(k+1)^2$,
\begin{equation}\label{eq:excess}
  F_c(n)-n\Gamma_n(c)>\sqrt{2(1-kc)n}+\frac k2-\frac52 .
\end{equation}
In fact, for any real sequence $T$ of period $Q\ge1$ we have
$|F_c(n)-nT(n)|\to\infty$ as $n$ tends to infinity through multiples
of $QL_c$.
\end{cor}
\begin{proof}
In these ranges $c<1/2$ and the table in Section~\ref{sec:input} gives
$S(c)=c-1/(k+1)$. On multiples of $L_c$ we have $\Gamma_n(c)=S(c)$
by~\eqref{eq:threshold}. Theorem~\ref{th:finite} gives~\eqref{eq:excess}.
On multiples of $QL_c$ the sequence $T$ is constant. If this constant is
$S(c)$, use~\eqref{eq:excess} and $kc<1$. Otherwise $F_c(n)/n\to S(c)$
on the progression, and the absolute error grows linearly.
\end{proof}

\lead{The cutoff $17/36$}
For $17/36\le c<1/2$ one has $\Gamma_n(c)=c-1/3$ precisely when
$6\mid n$. Indeed, if $6\nmid n$ then $g(n)\le3$ and $c/3>c-1/3$.
If $6\mid n$ then $g(n)\ge4$ and $p(n)\ge5$. Now $c/4\le c-1/3$,
and $P_5(17/36)=5/36$. The Lipschitz bound gives
$P_{p(n)}(c)\le P_5(c)\le c-1/3$.
Thus $L_{17/36}=6$ and, for $6\mid n$ and $n\ge72$,
\[
  F_{17/36}(n)-5n/36>\sqrt n/3-3/2.
\]
At $n=36s^2$ the direct construction on the first page gives the lower
bound $2s$ for this difference, including $s=1$.

\newpage
\section{An exact finite calculation}\label{sec:finite}
The preceding sections concern the leading term and its error. For
individual values of $n$ we give a recursion using only sets of integers.
The starting point is the subset-sum update in~\cite[\S\S8--10]{H}.
Instead of retaining the subset sums already formed, we keep the
positive sums that must still be avoided.

Let $I(x,k)=\{x,\ldots,x+k-1\}$, where $x\ge1$ and $k\ge0$, with
$I(x,0)=\varnothing$. For a finite set $R$ of positive integers put
\[
  R_x=R\cup\{r-x:r\in R,\ r>x\}.
\]
Define $D(x,0,R)=0$. For $k>0$, if every $r\in R$ is at most $2x$, set
\begin{equation}\label{eq:terminal}
  D(x,k,R)=|I(x,k)\setminus R|.
\end{equation}
In all other cases put $u=D(x+1,k-1,R)$ and set
\begin{equation}\label{eq:recursive}
 D(x,k,R)=
 \begin{cases}
 u,&x\in R,\\
 \max\{u,1+D(x+1,k-1,R_x)\},& x\notin R.
 \end{cases}
\end{equation}

\begin{thm}\label{th:exact}
The largest size of a subset of $I(x,k)$ having no subset sum in $R$
is $D(x,k,R)$. In particular, for $n\ge1$ and $c>0$,
\[
  F_c(n)=D(1,\fl{cn},\{n\}).
\]
\end{thm}
\begin{proof}
We induct on $k$. The empty interval gives zero. The sum of any two
distinct elements of $I(x,k)$ is at least $2x+1$. Thus in the case
of~\eqref{eq:terminal} one need only omit the elements of $R$.

Otherwise, omitting $x$ gives the maximum $u$ by induction. This is
compulsory when $x\in R$. When $x\notin R$, suppose we include $x$.
A forbidden sum not using $x$ is a subset sum in $R$ of the remaining
elements. A forbidden sum using $x$ has the form $x+s=r\in R$, where
$s>0$ is a subset sum of the remaining elements. Conversely, every
occurrence of such an $s=r-x$ gives a forbidden sum on adjoining $x$.
Avoiding $R_x$ is therefore necessary and sufficient on the remaining
interval. The induction hypothesis gives the second branch
of~\eqref{eq:recursive}.
\end{proof}

\lead{Example}
Take $m=6$, $n=12$. If $1$ is chosen, the remaining forbidden sums
are $11$ and $12$. If $2$ is chosen next, they are $9,10,11,12$.
After also choosing $3$, the forbidden sums are $6,7,\ldots,12$.
Of $4,5,6$ one can take either $4$ or $5$, but neither $6$ nor both
$4$ and $5$. The full recursion gives $D(1,6,\{12\})=4$, attained by
$\{1,2,3,4\}$. One can also check the upper bound by hand. The three
sets $\{1,5,6\}$, $\{2,4,6\}$ and $\{3,4,5\}$ all sum to $12$ and
have empty common intersection. Deleting any one element from
$\{1,\ldots,6\}$ leaves at least one of the three sets intact.

\lead{Stopping the recursion}
Starting with $R=\{n\}$, every subsequent target is at most $n$. As
soon as $x\ge\cl{n/2}$, formula~\eqref{eq:terminal} applies. Thus along
any branch there are at most $\min(m,\fl{(n-1)/2})$ decisions before
the remaining set can be counted directly, where $m=\fl{cn}$. The
running-time estimate in~\cite{H} concerns the different algorithm
given there.

\newpage
\section{Earlier and concurrent work}
For $0<c<1$ the sequence $F_c(n)/n$ does not converge.
Zhuang et al.~\cite[\S1.1]{Z} give the history of this result, including
the contributions of Beyer de Ryke and Principia Math.
Matijasevick~\cite[Theorem 1.4]{M} determined the upper limit $c/2$ and
obtained limits in classes specified by the least nondivisor.
ChanTinPing~\cite{Chan} determined the lower limit for every fixed $c$.

The December 8 version of this paper~\cite{H} expressed the leading term
for fixed $c$ as a supremum of periodic functions. In particular, for
each prescribed accuracy one could use $\gcd(n,Q)$ for a suitable $Q$.
Section~\ref{sec:finite} gives a simpler finite calculation alongside
the asymptotic results.

The explicit formula of Zhuang, Li, Cai and Yang~\cite{Z}, dated
December 17, gives the least period for each fixed $c$.
It supplies the starting point in Section~\ref{sec:input}. Here we
prescribe $Q$ first and require the error bound to hold for every $c$.
The resulting optimization gives Theorems~\ref{th:main}
and~\ref{th:budget}. Theorem~\ref{th:interior} treats the corresponding
question of exact periodicity on an interval.

The square-root contribution is already implicit in the triangular
number in Davis's interval formula~\cite{Davis}. Section~\ref{sec:error}
locates explicit ranges where this construction exceeds $n\Gamma_n(c)$
by a quantity tending to infinity. A matching upper bound for the error
is a separate question.

\section{Formal verification}
The Lean 4.36.0 project uses the formalization of~\cite{Z} at the revision
in~\cite{ZLean}. In particular the fixed-$c$ asymptotic formula, its lower
bound, the evaluation of $S$ and the period criterion are imported theorems.
For the logarithmic limits we use \lcode{WeakPNT} from~\cite{PNT}.

The following declarations are in the namespace \lcode{Forbidden}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\toprule
\co Statement & \co Lean declarations\\
\midrule
Theorem~\ref{th:main} & \lcode{minimax}, \lcode{shift\_size}, \lcode{gap\_attained}\\
Lemma~\ref{lem:uniform} and Theorem~\ref{th:profile} &
\lcode{uniform\_main}, \lcode{profile\_iff}, \lcode{shift\_iff}\\
Theorem~\ref{th:classes} & \lcode{class\_test}\\
Theorem~\ref{th:budget} & \lcode{exact\_budget}, \lcode{all\_optimal}, \lcode{log\_law}\\
Corollary~\ref{cor:accuracy} & \lcode{accuracy}, \lcode{modulus\_min}, \lcode{accuracy\_log}\\
Theorem~\ref{th:interior} & \lcode{common\_iff}, \lcode{interior\_test}, \lcode{interior\_arithmetic}\\
Corollary~\ref{cor:growth} & \lcode{interior\_log}, \lcode{individual\_log}\\
Theorem~\ref{th:finite} & \lcode{finite\_surplus}\\
Corollary~\ref{cor:surplus} & \lcode{multiple\_surplus}, \lcode{unbounded\_on\_progression}\\
Theorem~\ref{th:exact} & \lcode{count\_correct}, \lcode{integer\_answer}, \lcode{finite\_answer}\\
Examples & \lcode{sixty}, \lcode{central\_period}, \lcode{six\_surplus}, \lcode{square\_example}\\
\bottomrule
\end{tabular}
\end{center}
In \lcode{Statements.lean}, $F_c(n)$ is defined by maximizing over finite
sets and testing every subset. In \lcode{Recursion.lean}, the theorem
\lcode{finite\_answer} equates this maximum, in the formulation
of~\cite{formal}, with our recursion. We set $F_c(0)=0$.

Theorem~\ref{th:main} is expressed using
eventual inequalities. An error $e$ is attainable if some periodic $T$
satisfies $|f_n(c)-T(n,c)|\le e+\varepsilon$ for every $\varepsilon>0$,
all sufficiently large $n$ depending only on $\varepsilon$, and all $c>0$.
The project checks that the only axioms used are propositional
extensionality, classical choice and quotient soundness.

\newpage
\thispagestyle{last}
\lead{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.2 Astra in the original paper and GPT-6 (Codex) in this
revision. The author is responsible for the content.

\end{document}